\documentclass[11pt,a4paper]{article}
\usepackage[top=28mm,bottom=27mm,left=29mm,right=29mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{graphicx,booktabs,array,enumitem,xcolor,fancyhdr}
\usepackage{lmodern}
\definecolor{teal}{gray}{.04}
\definecolor{ink}{gray}{0}
\definecolor{shade}{gray}{.25}
\usepackage[unicode,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={Kevin Cui},pdftitle={Rigidity and quadratic sampling scales for conic mixtures},
pdfsubject={Exponential and Stieltjes kernels, positive diagonal actions and prescribed rate sequences}}
\setlist[itemize]{leftmargin=1.5em,topsep=3pt,itemsep=3pt}
\setlist[enumerate]{leftmargin=1.9em,topsep=3pt,itemsep=3pt}
\allowdisplaybreaks[2]
\newtheoremstyle{core}{9pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{core}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Rp}{\mathbb R_+}

\newcommand{\1}{\mathbf 1}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\cl}{\operatorname{cl}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\spanR}{\operatorname{span}}

\newcommand{\bK}{K^\vee}

\newcommand{\source}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1}#2}

\newcommand{\D}{\mathcal D}
\newcommand{\dd}{\mathfrak d}
\newcommand{\ddist}{\operatorname{dist}_\infty}
\newcommand{\Diag}{\operatorname{diag}}

\newcommand{\rates}{\Lambda}
\newcommand{\obs}{\mathcal S}
\newcommand{\spec}{\mathcal X}
\newcommand{\Kdel}{K_\Delta}
\newcommand{\marg}{\mathcal M}
\newcommand{\Grid}{\Delta\mathbb Z}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\large\bfseries Kevin Cui}\hfill{\sffamily\small December 2026}\par\vspace{9pt}
{\noindent\color{ink}\bfseries\fontsize{22}{26}\selectfont
Rigidity and quadratic sampling scales\\[2pt] for conic mixtures\par}
\vspace{8pt}
\noindent{\sffamily\color{shade}When the minimum number of readings fixes the observation times}
\vspace{9pt}
\begin{abstract}
A fixed design must distinguish an arbitrary positive mixture
with amplitudes in a cone from a nonnegative signal on \(N\)
prescribed rates with one or more amplitudes outside the cone by
a fixed margin. Each scalar reading has bounded error.
At the minimum budget, feasible exponential designs
are exactly translates of one time set on each coordinate factor.
The translations must generate diagonal automorphisms of that
factor. For the Stieltjes kernel, a coordinate-indecomposable cone with discrete
diagonal symmetries modulo scalars forces synchronization for
two or three rates. From four rates on, one fixed cone in three dimensions
with discrete symmetries admits different time sets for suitable rates. We prove sharp quadratic growth of
the required ratios of extreme times and rates for this cone. A nested sequence attains this
order if rates may be inserted in any position. For increasing
rates the sharp tail criterion, up to a fixed initial set and a
common scaling, is summability of the inverse square roots.
The proofs combine conic separation, return probabilities on a
finite graph, analytic zero counting and real-rooted interpolation.
\end{abstract}

\section{The design question}\label{sec:intro}

Suppose three sensors observe a decay process. Each component of the
process has an amplitude vector subject to the same constraint.
The observation times for the three sensors may be different. Can
one certify that a constraint fails at an individual decay rate,
even when a competing explanation may introduce arbitrary extra
rates? We ask which time sets retain this ability at the smallest
possible budget and some strictly positive error level.

Two kernels that agree on the minimum budget give distinct answers.
For exponential decay, a sensor may shift its entire time set only
when the constraint permits a corresponding scaling. For a
Stieltjes transform even the spacings can change. One of our examples
has a discrete group of scalings. The transition from three to
four rates changes whether an asynchronous design exists. For this
cone the minimum budget grows linearly while the smallest
ratios of extreme times and rates grow quadratically.

\subsection{Definitions}

Let \(K\subsetneq\Rp^s\) be a full-dimensional closed convex cone
in the nonnegative orthant. Write \(\bK=\{v:v\cdot u\ge0\ \forall u\in K\}\)
and \(d(y)=\ddist(y,K)\).
Fix \(N\ge2\), \(0<\lambda_1<\cdots<\lambda_N\), and \(\gamma>0\).
The two kernels and their rate domains are
\[
 \begin{array}{lll}
 k(t,x)=e^{-tx} & t\ge0,& x\in\spec=[0,\infty),\\
 k(t,x)=1/(t+x)& t>0,& x\in\spec=(0,\infty).
 \end{array}
\]
Write \(k_i(t)=k(t,\lambda_i)\).
The hypotheses consist of
\begin{align}
  \mathcal G&=\left\{Y(t)=\int k(t,x(w))a(w)\,d\mu(w):
                              a(w)\in K\right\}, \label{eq:G}\\
  \mathcal B&=\left\{X(t)=\sum_{i=1}^N k_i(t)y_i:
                   y_i\ge0,\quad\max_i d(y_i)\ge\gamma\right\}.
                  \label{eq:B}
\end{align}
The measure is finite and positive on any parameter space, the
rate measurable, and the amplitude integrable and cone-valued
almost everywhere. In particular every finite legal mixture is
allowed. There is no common mass bound over the two classes.

A design is a finite set of positions \((e,t)\), fixed before any
values are read. Its column \(S_e\) is the list of distinct times
for coordinate \(e\). Each value is reported to absolute error at
most \(\delta\), without any probabilistic assumption. A design
\emph{works at \(\delta\)} if a decision rule correctly distinguishes
the classes for every such error assignment. Equivalently every
pair \(Y,X\) must differ by strictly more than \(2\delta\) at some
selected position. We call a design \emph{feasible} if it works at
some \(\delta>0\). All budgets count individual scalar readings,
and all times and rates are finite.

A coordinate is essential if changing just that coordinate of some
nonnegative vector can change membership in \(K\). We remove
inessential coordinates, which form an independent orthant by
replacing their values one at a time. Distances of nonnegative
vectors are unchanged, and a pair on the remaining coordinates
extends by zero. Thus \(s\) below counts only essential coordinates.

Use the finest decomposition of \(K\) as a product over a partition
of these coordinates. Its parts are called blocks. Such a partition
is possible exactly when every corresponding coordinate projection,
viewed as zeroing out the other entries, maps \(K\) into itself.
Indeed the projected vectors can then be added independently.
Two such partitions have a common refinement by composition of
projections. This proves uniqueness and also shows that \(K\) and
\(\bK\) have the same blocks, since coordinate projections are
self-adjoint. A cone with just one block will be called
\emph{coordinate-indecomposable}.

For a block \(I\), let \(K_I\) be its factor and put
\[
 \D_I=\{d>0:\Diag(d)K_I=K_I\},\qquad
 \dd_I=\{a\in\R^I:\exp(ha)\in\D_I\text{ for all real }h\}.
\]
All exponentials of vectors are entrywise. We say the diagonal
symmetries are discrete modulo scalars if
\(\dd_I=\R\1\). The equivalence to discreteness of the normalized
logarithm group is proved in Section~\ref{sec:scale}.

\subsection{Main conclusions}

Throughout let \(m=2N-1\). For either kernel the minimum budget
for feasibility is \(ms\), with \(m\) distinct times in every column.
A minimum-size design below always means a candidate with exactly
\(m\) distinct times in each essential column. Unequal allocations
with the same total size fail the necessary condition.
On a block we use \emph{synchronous} to mean that the columns have
identical time sets. An asynchronous block has at least two distinct
ones.

\begin{theorem}[Exponential schedules]\label{thm:ex}
An exponential design of minimum size is feasible if and only if
each block \(I\) admits an \(m\)-point time set \(U_I\) and
\(a\in\dd_I\) with
\[
                   S_e=U_I+a_e\qquad(e\in I).
\]
For any such design the exact range of positive errors is
\[
             0<2\delta\le\gamma\min_{e,j} E_j(S_e),
\]
where \(E_j\) is the scalar approximation error in
\eqref{eq:err}. In particular a polyhedral cone forces
synchronization within each block.
\end{theorem}

\begin{theorem}[Stieltjes schedules]\label{thm:st}
Consider a coordinate-indecomposable cone and designs with
exactly \(m\) distinct times on each essential column.
\begin{enumerate}
\item If all columns are translates and the Stieltjes design is
feasible, they coincide. Thus on the common positive time domain, feasibility at minimum
size for both kernels is equivalent to synchronization on the block.
\item If \(\dd\) contains a nonconstant vector, asynchronous Stieltjes
designs exist for every prescribed rate list and every nondegenerate
compact positive time window.
\item With only scalar diagonal automorphisms, every feasible
Stieltjes design is synchronous. With discrete symmetries modulo
scalars the same holds when \(N=2,3\).
\item One fixed cone in \(\Rp^3\) with diagonal automorphisms
forming an infinite cyclic group modulo scalars admits asynchronous
Stieltjes designs for every \(N\ge4\), for suitable rate lists.
\end{enumerate}
\end{theorem}

For an asynchronous Stieltjes design let \(a,b\) be the smallest
and largest times over all columns, and set
\begin{equation}\label{eq:kappa}
 \kappa=\frac{(\lambda_1+b)(\lambda_N+a)}
              {(\lambda_1+a)(\lambda_N+b)}
 <\min\{b/a,\lambda_N/\lambda_1\}.
\end{equation}

\begin{theorem}[Quadratic scale]\label{thm:quadratic}
For any fixed coordinate-indecomposable cone with discrete diagonal
symmetries modulo scalars, every feasible asynchronous Stieltjes
design of minimum size satisfies \(\kappa\ge c_K N^2\), with
\(c_K>0\). For the single cone in Theorem~\ref{thm:st}(4),
there are rate sets
\[
             \rates_4\subset\rates_5\subset\cdots,\qquad
             |\rates_N|=N ,
\]
and feasible asynchronous designs of minimum size at each stage,
with all times and rates in \([c,CN^2]\) for fixed \(c,C>0\).
\end{theorem}

An insertion in this theorem may occur anywhere in the rate list.
Appending only a new maximum leads to a different condition.
\begin{theorem}[Increasing lists]\label{thm:series}
Under the lower-bound hypotheses of Theorem~\ref{thm:quadratic},
suppose every sufficiently long prefix of a strictly increasing
sequence \((\lambda_i)\) allows such an asynchronous design. Then
\[
                       \sum_i\lambda_i^{-1/2}<\infty .
\]
Conversely, for the same example cone as above there is a fixed
four-point list \(\rates_0\) such that for any strictly increasing
positive sequence \((r_i)\) satisfying this sum condition, one
can choose a single \(M>0\) with \(Mr_1>\max\rates_0\) for which
all \(\rates_0\cup\{Mr_i:1\le i\le n\}\), \(n\ge0\), admit
such designs. Times can be confined to \([c,C(n+4)^2]\), with
constants independent of the sequence.
\end{theorem}

In particular \(r_i=i^2(\log(i+1))^\alpha\) has the required tail
property exactly when \(\alpha>2\), up to any initial adjustment to
make the list increasing. The positive error levels in the
constructions may decrease with \(N\). The schedules themselves
need not be nested.

\subsection{Connections and proof strategy}

Positive-measure reconstruction from Chebyshev systems appears in
de Castro and Gamboa \cite{castro} and Eftekhari et al.\ \cite{eftekhari}.
Truncated moments of positive matrix-valued measures are treated by
M\"adler and Schm\"udgen \cite{matrix}. Our design criterion concerns a
common vector representation under a promise on just one of the
two hypotheses. We use the zero count to derive a diagonal
cone-preservation problem in Section~\ref{sec:dual}.

For the exponential kernel we place two nearby lists of rates
in alternating order. The resulting linear dependence normalizes
a positive transition rule on a bipartite graph. First-return
probabilities recover cycle products and hence diagonal similarity.
The connection between cyclic products and diagonal similarity
is classical \cite{cycle}. Our projection argument is a coordinate
analogue of the relation between extremality of the identity and
indecomposability, studied by Loewy and Schneider \cite[Thm.~3.3]{loewy}.
Here all decompositions must respect the measured coordinates.
The passage from similarity to equal time spacings uses periodic
identities for ratios of exponential sums.
Section~\ref{sec:steps} gives a finite test.

For Stieltjes data the same interpolation conditions turn into
constraints on polynomials with negative real roots. The lower bound
uses sign changes for the squared Cauchy kernel, a classical example
of total positivity \cite[pp.~1--2]{simon}, and an analytic
estimate on a strip. Extremal problems involving prescribed critical
points and Blaschke products have an extensive theory, including
\cite{kraus}. We use a disk map and elementary zero factors to keep
the constants independent of the number of rates.
The construction in Sections~\ref{sec:seed}--\ref{sec:nested}
has to realize actual measurement times. It arranges pairs of
real roots near a moving endpoint and proves a sign change for
each one separately.

The inverse-square-root series in Theorem~\ref{thm:series} also
appears in classical rational approximation. In
Section~\ref{sec:notes} we give the exact change of variables to
Akhiezer's density theorem \cite[Thm.~5.4]{pinkus}, and construct
two smooth probability densities whose Stieltjes transforms agree
exactly on any prescribed increasing list satisfying the convergence
condition. Their positive and negative integer moments agree as well. The finite sampling theorem imposes
additional restrictions on the number of times, the sign and
simplicity of roots and the cone used across all prefixes.

\section{A diagonal criterion at minimum size}\label{sec:dual}

Set \(L=\bK\). This cone contains the nonnegative orthant and
is pointed, since \(K\) is full-dimensional.
Let \(A_x y=(k(t,x)y_e)_{(e,t)\in\obs}\) be the measurement map
at a single rate. Denote the vector of observations of a signal
\(Y\) by \(\obs Y\), and write \(f_w(x)=A_x^* w\).
For each target \(j\), define
\begin{align*}
 V &=\{v\in L:\norm v_1\le1\},\\
 U_j&=\{f_w(\lambda_j):\norm w_1\le1,\quad
     f_w(x)\in L\ (x\in\spec),\quad f_w(\lambda_i)=0\ (i\ne j)\}.
\end{align*}

\begin{proposition}\label{prop:dual}
The normalized distance between the reading sets satisfies
\begin{equation}\label{eq:R}
 R:=\frac1\gamma
    \inf_{Y\in\mathcal G,\,X\in\mathcal B}
                \norm{\obs Y-\obs X}_\infty
    =\min_j\max\{r\ge0:rV\subset U_j+\Rp^s\}.
\end{equation}
In particular feasibility is equivalent to \(R>0\).
\end{proposition}
\begin{proof}
Fix \(y\ge0\) on layer \(j\) and allow arbitrary nonnegative
amplitudes at every other prescribed rate. Let \(\mathcal C\) be
the cone of readings of finite legal mixtures. The infimum distance
is the distance of \(A_{\lambda_j}y\) to
\[
               W_j=\cl\left(\mathcal C-
                      \sum_{i\ne j} A_{\lambda_i}\Rp^s\right).
\]
Allowing integrals does not change this closed cone. Indeed a
linear functional nonnegative on each atomic reading vector
remains nonnegative on the integral.
A functional nonnegative on \(W_j\) must satisfy \(f_w(x)\in L\)
for every rate, and \(f_w(\lambda_i)\le0\) entrywise when \(i\ne j\).
Pairing these last vectors with a strictly positive point of \(K\)
forces them to vanish. These conditions also suffice.

By separation of a closed convex cone and an open cube the
distance just obtained is
\[
 d_j^{\obs}(y)=\max_{u\in U_j}(-u\cdot y),\qquad
 d(y)=\max_{v\in V}(-v\cdot y).
\]
Thus \(d_j^{\obs}(y)\ge r d(y)\) for every \(y\ge0\) if and only
if \(rV\subset U_j+\Rp^s\). For necessity, strictly separate
a point outside this closed convex sum. The separating functional
bounded below on the sum must be nonnegative. The maximum in
\eqref{eq:R} exists since the feasible set of \(r\)'s is closed
and some nonnegative \(y\) lies outside \(K\). Homogeneity and
the union over offending layers now give \eqref{eq:R}.
\end{proof}

\paragraph{Zero counts.}
For distinct real \(t_l\), any nontrivial combination of
\(q\) functions \(k(t_l,\cdot)\) has at most \(q-1\) real zeros
with multiplicity on the rate domain. In the exponential case this
holds on the entire real line, even with polynomial multipliers
if a polynomial of degree \(a\) counts as \(a+1\) terms.
To see this, divide by one exponential and differentiate. This
removes one term, counting multiplicity, and reduces the required
zero count by at most one by Rolle's theorem. Independence follows
successively by the growth of distinct exponentials at infinity.
For the rational kernel clear the distinct linear denominators
and use the degree of the numerator and uniqueness of the residues.
The same argument in time applies to specified kernels and their
first rate derivatives, counting each such pair as two terms.
The rational case then has double poles and unique principal
parts.

\begin{proposition}\label{prop:criterion}
Feasibility requires at least \(m\) distinct positions on every
essential column. At exactly \(m\) in each column, let
\(F_{ej}\in\spanR\{k(t,\cdot):t\in S_e\}\) be specified by
\begin{equation}\label{eq:F}
 F_{ej}(\lambda_i)=\mathbf1_{i=j},\qquad
 F_{ej}'(\lambda_i)=0\quad(i\ne j).
\end{equation}
These functions exist uniquely. All \(m\) terms occur and
each function is strictly positive except at its prescribed double
zeros. The design is feasible if and only if
\begin{equation}\label{eq:diag}
                \Diag_e(F_{ej}(x))K\subseteq K
                 \qquad(j=1,\ldots,N,\ x\in\spec).
\end{equation}
\end{proposition}
\begin{proof}
For any function in the definition of \(U_j\), the derivative
vanishes at each nontarget rate. Indeed the positive and negative
one-sided directions there both belong to \(L\), which is pointed.
If a column has fewer than \(m\) terms, the \(2N-2\) prescribed
zeros with multiplicity force its function to vanish identically.
An inside and an outside point differing only there then give
\(d_j^{\obs}(y)=0\) at the outside point. This is impossible by
Proposition~\ref{prop:dual}.

With \(m\) terms the homogeneous form of \eqref{eq:F} has \(m\)
zeros counting multiplicity, giving invertibility. The prescribed
double zeros exhaust the zero bound. This proves the remaining
claims about \(F_{ej}\), including strict positivity off these
nodes on the entire real line for the exponential kernel.

Write \(M_j(x)=\Diag_e(F_{ej}(x))\). A self-adjoint matrix
preserves \(K\) if and only if it preserves \(L\).
For \(R>0\), write \(Rv=u+q\), \(v\in V,\ u\in U_j,\ q\ge0\).
Uniqueness gives \(M_j(x)u=f_w(x)\in L\) for the weights of \(u\).
Also \(M_j(x)q\ge0\), so \(M_j(x)v\in L\).
Conversely under \eqref{eq:diag} the function \(M_j(x)rv\) is
admissible in \(U_j\) for every \(v\in V\) if \(r>0\) is at most
the reciprocal of the largest coefficient one-norm among all
the \(F_{ej}\). Thus \(R>0\).
\end{proof}

Any \(m\) common distinct times work, since \eqref{eq:diag} is
then scalar. This proves the minimum budget statement.
Henceforth any candidate with \(ms\) positions and fewer than
\(m\) distinct times in any essential column is rejected before
applying tests based on \eqref{eq:F}.

\subsection{The strict gap and a necessary bound}

For any \(m\)-point table \(S\), define
\begin{equation}\label{eq:err}
 E_j(S)=\min_{p\in V_j}\max_{t\in S}|k_j(t)-p(t)|,\qquad
 V_j=\spanR\{k_i,\partial_x k(\cdot,\lambda_i):i\ne j\}.
\end{equation}
Let \(F_j\) in \eqref{eq:F} for this table have coefficients
\(w_t\). Then
\begin{equation}\label{eq:errnorm}
                         E_j(S)=1/\sum_{t\in S}|w_t|>0.
\end{equation}
Indeed the evaluations of \(V_j\) have codimension one by the zero
count. The functional with coefficients \(w_t\) annihilates them
and pairs to one with \(k_j\). The coefficients alternate in sign.
They are proportional to the signed maximal minors of an evaluation
matrix of \(V_j\). Every ordered minor is nonzero and their signs
agree by continuity on the connected set of increasing times.

If \(d(y_j)>0\), choose \(v\in L\) with
\(\norm v_1=1,\ -v\cdot y_j=d(y_j)\).
For any legal \(Y\), pairing \(Y-X\) with \(v\) and then with
the normalized coefficients gives
\begin{equation}\label{eq:strict}
                      \max_{t\in S}\norm{Y(t)-X(t)}_\infty
                           > E_j(S)d(y_j).
\end{equation}
For the weak inequality, the legal contribution is the integral
of \(F_j\) against a nonnegative scalar measure, divided by
\(\sum |w_t|\). Equality would force that measure to be supported at
the \(N-1\) other prescribed rates. The scalar difference would be
a combination of \(N\) ordinary kernels. It would also have to
alternate in sign at all \(m\) positions at a fixed nonzero
magnitude. This gives \(2N-2>N-1\) zeros, a contradiction.

For a minimum-size design, let \(v\in L\) have one-norm one and
\(v\cdot b_0=0\) at a point \(b_0\in K\) with all coordinates
strictly positive. Then
\begin{equation}\label{eq:harmonic}
 R\le\left(\sum_{e=1}^s\frac{|v_e|}{E_j(S_e)}\right)^{-1}.
\end{equation}
In fact \(Rv=u+q\) as in the preceding proof. Pairing with \(b_0\)
forces \(q=0\), so \(Rv\in U_j\). On each column the weights are
\(Rv_e\) times those of \(F_{ej}\). Their total one-norm is at
most one, giving \eqref{eq:harmonic}.

For each essential column \(e\) there is such a supporting
functional with \(v_e\ne0\). Take two nonnegative vectors inside
and outside the cone differing only there. Add to both a sufficiently
small positive multiple of an interior point. The inside point
is now interior, both are strictly positive, and the other is
still outside. A nonzero supporting functional at the crossing
point is strictly positive on the interior endpoint, so its
\(e\)-th entry is nonzero. The same statement holds on each
block, with the functional extendible by zero to the other blocks.

\section{Exponential schedules}\label{sec:interlace}

We prove Theorem~\ref{thm:ex}. The key is to compare two
translations of the same prescribed rate list. Their interlacing
produces a return probability equal to one for each sensor.
The cone forces equality of the individual return weights.

\subsection{First returns and diagonal actions}

\begin{lemma}\label{lem:level}
Suppose \(K\) is coordinate-indecomposable. If a diagonal matrix
\(D\) with entries in \([0,1]\) and its complement \(I-D\)
both preserve \(K\), then \(D\) is scalar.
\end{lemma}
\begin{proof}
For any diagonal entry \(a\), the powers
\[
 [(I-D+aI)(D+(1-a)I)]^n=[I-(D-aI)^2]^n
\]
preserve \(K\). They converge to the projection onto the
coordinates with value \(a\). Closedness gives preservation by
every such projection. The corresponding partition must be trivial.
\end{proof}

\begin{lemma}\label{lem:return}
For each coordinate \(e\) let \(B_e\) be a matrix positive on
the edges of a fixed finite strongly connected directed graph and
zero elsewhere. The entry in row \(i\), column \(j\) refers to the
edge \(j\to i\). Assume that each \(B_e\) has a strictly positive
left eigenvector with eigenvalue one and that
\[
                     \Diag_e((B_e)_{ij})K\subset K
\]
for each edge. On every coordinate block the matrices \(B_e\)
are positively diagonally similar.
\end{lemma}
\begin{proof}
Restrict to one block. Conjugate each matrix by the diagonal of
its left eigenvector, multiplying on the left by that diagonal
and on the right by its inverse. The resulting matrix is column
stochastic, and every closed path has its original weight.
We only use the normalization to compute sums of closed path
weights.

Fix a starting vertex. For each column the sum of the weights of
all its positive-length first-return paths is one. Indeed from
each vertex there is a positive-probability route of bounded
positive length to the starting vertex. A uniform length bound
and a positive probability lower bound exist on this finite graph.
Iteration shows that avoiding a return indefinitely has probability
zero.

For any one first-return path, the diagonal of its weights across
coordinates preserves \(K\), by multiplying the original edge
matrices. Its complement also preserves \(K\), by summing over
the other paths and taking a limit. By Lemma~\ref{lem:level} the
weights coincide on the block. Every closed path is a concatenation
of first returns, so its weights coincide as well.
For two matrices take ratios of corresponding edge weights.
Multiplying the ratios along a path from a fixed root to each
vertex gives a number independent of the path, as seen by appending
a common return path. Each edge ratio is therefore the quotient of
its final and initial vertex numbers. These positive numbers give
the desired similarity.
\end{proof}

\subsection{Interlacing the rates}

For one column \(e\), write \(S_e=\{t_1<\cdots<t_m\}\) and define
\[
 V_{i l}=e^{-\lambda_i t_l},\quad
 F_{ej}(x)=\sum_l W_{l j}e^{-x t_l},\quad
 P_e(h)_{ij}=F_{ej}(\lambda_i-h).
\]
The matrices \(V,W\) depend on \(e\) and satisfy
\[
 V W=I_N,\qquad P_e(h)=V D(h)W,\quad D(h)=\Diag_l(e^{h t_l}).
\]
For
\[
 0<h<h_0=\min\{\lambda_1,\min_{i<N}(\lambda_{i+1}-\lambda_i)\}
\]
both \(P_e(h)\) and \(P_e(-h)\) have strictly positive entries.
Consider the bipartite matrix
\begin{equation}\label{eq:blockB}
           B_e(h)=\begin{pmatrix}0&P_e(h)\\P_e(-h)&0\end{pmatrix}.
\end{equation}

\begin{lemma}\label{lem:interlace}
For every such \(h\) the matrix \(B_e(h)\) has a strictly positive
left eigenvector with eigenvalue one.
\end{lemma}
\begin{proof}
At the \(m=2N-1\) times consider the \(2N\) exponentials with
rates ordered as
\[
       \lambda_1-h<\lambda_1<\lambda_2-h<\lambda_2<\dots
                            <\lambda_N-h<\lambda_N .
\]
Their evaluation rows have exactly one dependence up to scale.
Deleting any row gives a nonzero determinant. All the resulting
determinants have the same sign because the ordered \(m\)-tuples
of rates form a connected set. The alternating signed minors
therefore separate the two lists into opposite sides of
\[
                    u^T V=v^T V D(h),\qquad u,v>0 .
\]
Right multiplication by \(W\) and by \(D(-h)W\) gives
\(u^T=v^T P_e(h)\) and \(v^T=u^T P_e(-h)\), respectively.
Thus \((v^T,u^T)\) is the required eigenvector.
\end{proof}

The simple rank calculation
\[
 P_e(h)P_e(-h)-I_N=V D(h)(WV-I_m)D(-h) W
\]
also guarantees an eigenvalue one, since the right side has rank
at most \(N-1\). The positivity needed for first returns comes
from the alternating minors.

\begin{figure}[ht]
\centering
\includegraphics[width=.96\linewidth]{interlacing.pdf}
\caption{Interlacing for three rates. Five time positions leave
one relation among six rows. Open and filled dots above contribute
to opposite sides of the relation. The two vertex sets below (open
and filled circles) are linked by the two matrices of shifted tests.}
\label{fig:interlace}
\end{figure}

\subsection{Recovering the entire time set}

By \eqref{eq:diag}, every edge in \eqref{eq:blockB} satisfies
Lemma~\ref{lem:return}. Fix columns \(e,p\) in the same block.
The matrices \(B_e(h)\) and \(B_p(h)\) are positively diagonally
similar for each \(h\). No regularity in \(h\) is required of the
conjugating matrices. Define
\[
                   R_j(x)=F_{ej}(x)/F_{pj}(x).
\]
Both functions in the quotient have exactly the same double
zeros. After removing these singularities the ratio is positive
and real analytic on the whole real line. We have used cone
preservation only at nonnegative rates.

In the upper right block every entry ratio is a row factor
divided by a column factor. In addition, returning along the
corresponding diagonal entries of the two blocks cancels the
conjugating factors. Thus
\begin{align}
 R_j(\lambda_i-h)R_k(\lambda_l-h)
       &=R_k(\lambda_i-h)R_j(\lambda_l-h),\label{eq:rectangle}\\
 R_j(\lambda_j-h)R_j(\lambda_j+h)&=1 .\label{eq:return}
\end{align}
The lower left block also gives \eqref{eq:rectangle} with
\(-h\). These identities hold first on a nonempty open interval
and therefore on the real line.

Using \(i=1,l=2\) we find that \(R_j/R_k\) is periodic with
period \(\lambda_2-\lambda_1\). Every earliest time coefficient
is nonzero, so
\[
 R_j(x)=b_j e^{-a_e x}(1+o(1)),\quad
 a_e=\min S_e-\min S_p,\quad b_j>0,\qquad x\to+\infty .
\]
Hence the periodic quotient has a finite positive limit and is
constant. In particular all the logarithmic derivatives
\((\log R_j)'\) are the same function \(g\).
By \eqref{eq:return}, \(g\) is symmetric about each \(\lambda_j\).
Reflecting twice gives period \(2(\lambda_2-\lambda_1)\).
The logarithmic derivatives of the original exponential sums have
limits at positive infinity, giving \(g(x)\to-a_e\). Thus \(g\)
is constant, and \(R_j(\lambda_j)=1\) yields
\begin{equation}\label{eq:Fshift}
        F_{ej}(x)=e^{-a_e(x-\lambda_j)}F_{pj}(x).
\end{equation}
All \(m\) coefficients occur, so independence of exponentials
gives \(S_e=S_p+a_e\).

Choose \(p\) to start earliest within the block. Now \(a_e\ge0\).
By \eqref{eq:diag} and \eqref{eq:Fshift}, division by the common
positive factor near any target shows that
\(D(x)=\Diag_e(e^{-a_e x})\) preserves the block cone for both
signs of all sufficiently small \(x\). Taking integer powers
extends this to every real \(x\), giving \(a\in\dd_I\).
Conversely if \(S_e=U_I+a_e\) with \(a\in\dd_I\),
\eqref{eq:Fshift} follows by the defining interpolation conditions
and gives \eqref{eq:diag}. This proves the schedule classification.

In a polyhedral block a positive diagonal automorphism permutes
the finitely many extreme rays of the dual. Some positive integer
power fixes each ray, and therefore the original diagonal entries
coincide on each such support. The connected components given by
overlap of these supports form a coordinate decomposition since
the extreme rays generate the dual. Hence all entries coincide
on an indecomposable block.

\subsection{The exact error at a translated design}

Take \(a_e\ge0\) and \(\min_{e\in I}a_e=0\) as above, and put
\(A_I=\max_{e\in I}a_e\).
Align the readings to \(U_I\). A layer at rate \(x\) acquires
amplitude \(D(x)y\) on this block. A legal integral remains legal
and finite since \(D(x)\) is a contraction for \(x\ge0\).
For prescribed amplitudes
\[
 \ddist(D(\lambda_j)y,K_I)\ge e^{-A_I\lambda_j}
                                        \ddist(y,K_I),
\]
by pulling a nearest point back by \(D(\lambda_j)^{-1}\).
The maximum-norm distance on a product is the largest distance on
a block. Translating the approximation space in \eqref{eq:err}
gives \(E_j(U_I+a)=e^{-a\lambda_j}E_j(U_I)\). Applying
\eqref{eq:strict} on an offending block therefore shows that every
actual pair of signals differs by strictly more than
\(\gamma\min_{e,j}E_j(S_e)\) somewhere in the design.

For the converse fix a latest column \(e\) of a block and any
target \(j\). Take \(v,b_0\) on this block as in
\eqref{eq:harmonic}, with \(v_e\ne0\). Replacing \(b_0\) by
\(D(\lambda_j)^n b_0\) and \(v\) by the one-norm normalization
of \(D(\lambda_j)^{-n}v\) gives another supporting pair.
The normalized absolute mass concentrates on the latest columns
where the approximation errors are equal. Taking \(n\to\infty\)
in \eqref{eq:harmonic} gives \(R\le E_j(S_e)\).
Doing this on each block and target proves the exact threshold,
including equality. This completes Theorem~\ref{thm:ex}.
\hfill\(\square\)

On a nondegenerate compact time interval the best threshold at
minimum size is thus \((\gamma/2)\max_{|S|=m}\min_j E_j(S)\)
and a common table suffices to attain it. To see existence,
allow repetitions in a compact set of \(m\)-tuples. The error
is upper semicontinuous as an infimum of continuous functions.
Repetitions give at most \(m-1\) distinct times, allowing exact
interpolation by \(V_j\). A maximum must therefore have distinct
times.

\section{Testing finitely many shifts}\label{sec:steps}

Fix the exponential kernel. Call a step \(h\in(0,h_0)\)
admissible for a design if
\[
      \Diag_e F_{ej}(\lambda_i\pm h)\ K\subset K
           \qquad\text{for all }i,j\text{ and both signs}.
\]
Each step denotes a finite family of matrix tests. The cost of
testing preservation of a given cone is not at issue here.

\begin{theorem}\label{thm:steps}
Let \(H=\lceil\binom{m+1}{2}^2/2\rceil\).
\begin{enumerate}
\item For any \(H\) distinct steps whose union with all the rate
differences generates a dense additive subgroup of \(\R\), a
minimum-size design is feasible if and only if each step is admissible.
\item For fixed rates, almost every ordered tuple of \(2m-1\)
steps suffices for this equivalence, simultaneously for every
time window, cone and number of columns.
\item If the steps and rate differences generate a discrete group,
their admissibility does not imply feasibility uniformly over cones
and time windows, even for arbitrarily many distinct steps.
\end{enumerate}
\end{theorem}

\begin{proof}
Feasibility implies admissibility. At each admissible step the
argument of Section~\ref{sec:interlace} gives \eqref{eq:rectangle}
and \eqref{eq:return} at both signs of \(h\) within each block.

Clear denominators in \eqref{eq:rectangle}. The two sides use
exponents in \(S_e+S_e+S_p+S_p\), at most
\(\binom{m+1}{2}^2\) distinct terms. In \eqref{eq:return} the
exponents lie in \((S_e-S_e)\cup(S_p-S_p)\), at most
\(2m(m-1)+1\) terms. Thus \(2H\) distinct signed steps make
both equations identities by the zero count.
By the ratio argument the schedules are translates.
In each block \eqref{eq:Fshift} then implies that \(D(x)\)
preserves the cone at \(x=\lambda_i-\lambda_j\pm h\), after
division by a strictly positive factor. Taking \(i=j\) gives
both signs of each step, and multiplication gives the rate
differences. Density and closedness now give the full group.
This proves the first assertion.

For the second, subtract the earliest time from each of two tables
separately. This does not change the truth of \eqref{eq:rectangle}
or \eqref{eq:return}, by the translation formula for a single table.
The pair is now parameterized by \(d=2m-2\) strictly ordered
positive times in two lists. Each cleared equation is of the form
\(G(z,h)=0\), jointly real analytic in this parameter \(z\) and the
step \(h\), since the interpolation matrices are invertible. If
the pair is not related by translation, at least one such \(G\)
is nonzero as a function of \(h\).

For this \(G\), consider \(q=d+1\) simultaneous zeros
\(h_1,\ldots,h_q\) when \(G(z,\cdot)\) is nonzero.
Stratify by their finite multiplicities \(k_1,\ldots,k_q\).
At any point of one stratum the equations
\[
       \partial_h^{k_i-1}G(z,h_i)=0\qquad (1\le i\le q)
\]
have an invertible diagonal Jacobian in the steps. By the implicit
function theorem that stratum is locally contained in a smooth
graph over \(z\). A countable cover suffices by second countability.
Each projection to the \(q\)-dimensional step space has measure
zero because a smooth map from dimension \(d<q\) is locally
Lipschitz. One can cover compact subcubes of its domain by
\(O(n^d)\) cubes of side \(1/n\), with total image volume bounded
by \(O(n^{d-q})\).

Take the countable union over multiplicities and the finite union
over equations. This already accounts for every pair of tables.
Outside the resulting null set, admissibility forces translation
in every block of every design. Excluding repeated steps and
commensurate tuples removes only another null set. The first
argument now applies.

Finally suppose all steps and differences are multiples of
\(\Delta>0\). Use the cone
\begin{equation}\label{eq:orbit}
   \Kdel=\cl\,\operatorname{cone}
      \{(e^{l\Delta},e^{-l\Delta},1): l\in\mathbb Z\}.
\end{equation}
Three distinct generating rays are independent. The cone
lies in \(\{(u,v,w)\ge0:w^2\le uv\}\) and contains both of the
first two coordinate axes. Each coordinate is essential, as can
be seen at \((1,1,1)\). The third coordinate cannot be separated
from either of the first two, since setting either to zero requires
the third to vanish. Thus the cone has one block.

Take time sets \(U,U+2,U+1\) for any \(m\)-point table \(U\)
of positive times. The required diagonal action, up to a common
positive factor, is \(\Diag(e^x,e^{-x},1)\). It preserves
\(\Kdel\) at every multiple of \(\Delta\) by shifting \(l\).
At \(x=\Delta/2\) the image of \((1,1,1)\) violates
\[
             u+e^\Delta v\ge(1+e^\Delta)w .
\]
The inequality holds on every generator since
\((e^{l\Delta}-1)(e^{l\Delta}-e^\Delta)\ge0\).
Hence all proposed steps pass, but the required full
one-parameter group fails. Theorem~\ref{thm:ex} gives infeasibility.
\end{proof}

\section{Changing to the Stieltjes kernel}\label{sec:rational}

We now assume \(x,t>0\) and \(k(t,x)=1/(x+t)\). Work on a single
coordinate block, so \(K\) is coordinate-indecomposable.
Use a polynomial for each column,
\[
                         D_e(x)=\prod_{t\in S_e}(x+t).
\]
We may multiply any of these polynomials by its own positive
constant. The normalized functions of \eqref{eq:F} are
\[
 F_{ej}(x)=\frac{D_e(\lambda_j)}{D_e(x)}
      \prod_{i\ne j}\left(\frac{x-\lambda_i}{\lambda_j-\lambda_i}\right)^2 .
\]
The numerator has degree \(m-1\), so partial fractions and the
interpolation conditions prove the formula. Thus feasibility means
\begin{equation}\label{eq:pres}
       \Diag_e\left(\frac{D_e(\lambda_j)}{D_e(x)}\right)K\subset K
                    \quad (1\le j\le N,\ x>0).
\end{equation}
At a nontarget node divide out the common positive factor off
the node and take a limit. Conversely any family of real
polynomials of degree \(m\) with positive leading coefficients
and \(m\) distinct negative roots in each polynomial gives
an actual design by taking the negatives of those roots.

Two consequences of \eqref{eq:pres} will be used repeatedly.
First, \((D_e(\lambda_i)/D_e(\lambda_j))_e\) belongs to \(\D\)
by interchanging the nodes. Second,
\begin{equation}\label{eq:lie}
              (D'_e(\lambda_j)/D_e(\lambda_j))_e\in\dd.
\end{equation}
To see this, put \(x=\lambda_j-h/n\), take the \(n\)-th power
and let \(n\to\infty\), for both signs of \(h\).

\subsection{Which translated tables survive?}

Suppose \(S_e=U+a_e\), with \(\min_e a_e=0\). Put
\[
           H(y)=\sum_{t\in U}\frac1{y+t},\qquad f=-H' .
\]
The vectors \((H(\lambda_i+a_e))_e\) belong to the linear space
\(\dd\). For \(d=\lambda_2-\lambda_1>0\), the function
\(H(y+d)\) is strictly concave as a function of \(H(y)\).
Indeed
\[
 f''f-(f')^2
 =6f\sum_{t\in U}(y+t)^{-4}
       -4\left(\sum_{t\in U}(y+t)^{-3}\right)^2
 \ge 2f\sum_{t\in U}(y+t)^{-4}>0
\]
by Cauchy--Schwarz. Therefore \(f(y+d)/f(y)\) increases strictly
in \(y\), whereas \(H(y)\) decreases strictly.

At any realized shift \(a_*\), take the tangent slope \(\rho\)
of this strictly concave function. The expression
\(H(\lambda_2+a)-\rho H(\lambda_1+a)\) is uniquely maximized at
\(a_*\). Subtract its maximum, multiply by a positive parameter
and exponentiate entrywise. These diagonal operators preserve the
cone. Sending the parameter to infinity gives the projection onto
the coordinates with shift \(a_*\). Since every level set can be
projected onto, there is just one shift. This proves part~1 of
Theorem~\ref{thm:st}, using Theorem~\ref{thm:ex} for the
intersection statement.

\subsection{Continuous diagonal directions}

Given a nonconstant vector \(a\in\dd\), take \(D\) monic of degree
\(m\), with simple roots the negatives of interior times in the
desired window. For small nonzero \(\epsilon\) use
\[
 D_e(x)=D(x)+\epsilon a_e\prod_i(x-\lambda_i),\qquad
 q(x)=\epsilon\prod_i(x-\lambda_i)/D(x).
\]
Since \(N<m\), all polynomials remain monic and the simple negative
roots persist in their windows by a sign change on disjoint
intervals. All polynomials have the same values at the prescribed
nodes. The required diagonal, up to a common positive scalar, is
\[
        \Diag_e(1+q(x)a_e)^{-1}
          =\int_0^\infty e^{-v}\Diag_e(e^{-v q(x)a_e})\,dv .
\]
The integral converges entrywise since \(1+q(x)a_e>0\).
Each integrand preserves the cone. This proves part~2 and gives
actual nonsynchronous schedules for every rate list.

\subsection{The low-order obstruction}

Assume \(\dd=\R\1\). By \eqref{eq:lie} the logarithmic derivatives
at node \(i\) have a common value \(\tau_i\) across columns.
If \(\D\) has only scalar elements, normalize every polynomial
to one at \(\lambda_1\). All values and first derivatives then
agree at the \(N\) nodes. Differences have \(2N\) zeros counted
with multiplicity and degree at most \(2N-1\), so all tables
coincide.

Allowing nonscalar discrete automorphisms, Hermite interpolation
still yields the same basis in every column,
\begin{align}
 D_e(x)&=\sum_i H_i(x)D_e(\lambda_i),\label{eq:H}\\
 H_i(x)&=
 \prod_{j\ne i}\left(\frac{x-\lambda_j}{\lambda_i-\lambda_j}\right)^2
 \left[1+(x-\lambda_i)
       \left(\tau_i-2\sum_{j\ne i}\frac1{\lambda_i-\lambda_j}\right)\right].
 \notag
\end{align}
The bracket for \(i=1\) is positive for \(x>\lambda_1\).
At the last node,
\[
 \tau_N=\sum_{t\in S_e}\frac1{\lambda_N+t}
            <\frac{2N-1}{\lambda_N},
 \qquad 2\sum_{j<N}\frac1{\lambda_N-\lambda_j}>
                                        \frac{2N-2}{\lambda_N}.
\]
Thus the last bracket is positive for \(0<x<\lambda_N\).
For \(N=2\) choose a point strictly between the nodes.
For \(N=3\) choose one close to the middle node and different
from it, since the middle bracket is one at that node.
Either choice gives \(H_i(x)>0\) for all \(i\).
Dividing \eqref{eq:H} by \(D_e(x)\) therefore writes the identity
as a sum of nonnegative diagonal maps preserving \(K\).
Lemma~\ref{lem:level} makes every summand scalar. The normalized
polynomials now agree by the same double interpolation.
This proves part~3. The four-node example that makes this bound
sharp will be constructed in Section~\ref{sec:seed}.

\section{A necessary quadratic scale}\label{sec:scale}

Keep the Stieltjes kernel and discrete diagonal symmetries modulo
scalars on one block. The group
\[
    \Gamma=\{(\log d_e-\log d_1)_e:d\in\D\}
\]
is a closed additive subgroup. Normalize the first diagonal entry
to one when taking limits and use closedness on the maps and
their inverses. If nonzero elements tend to zero, take a convergent
subsequence of their unit directions. Approximating each multiple
of the limit by integer multiples of the original vectors gives
a line of nonscalar logarithms, contradicting \(\dd=\R\1\).
The converse is immediate. If the group is trivial, synchronization
was proved in Section~\ref{sec:rational}. Otherwise put
\[
               \sigma_K=\inf_{0\ne u\in\Gamma}\norm u_\infty>0 .
\]

\begin{proposition}\label{prop:scale}
For every feasible asynchronous minimum-size design,
\[
                   \kappa\ge
           \frac{N^2}{4\max\{1,\log(256/\sigma_K)\}^{\,2}}.
\]
\end{proposition}

\subsection{An integer bound from additional zeros}

Write \(H_e(x)=\log(D_e(x)/D_1(x))\) and \(H=(H_e)_e\).
We have \(H'(\lambda_i)=0\) and
\(H(\lambda_i)-H(\lambda_j)\in\Gamma\). Let \(p\) count the
gaps between consecutive nodes at which the vector value changes.
If \(p=0\), the normalized polynomials agree by double interpolation.
For an asynchronous design,
\begin{equation}\label{eq:change}
 p\ge1,\qquad
 \sum_{i<N}\norm{H(\lambda_{i+1})-H(\lambda_i)}_\infty\ge p\sigma_K .
\end{equation}

Fix coordinate \(e\) and use the signed counting function
\[
     S(t)=\#\{u\in S_e:u\le t\}-\#\{u\in S_1:u\le t\}.
\]
Its absolute size can be bounded by the number of changes,
even if almost all the positions in the two columns differ.

\begin{lemma}\label{lem:sign}
One has \(\norm S_\infty\le p\).
If \(S_e\ne S_1\), the stronger bound
\(\norm S_\infty+|S_e\cap S_1|\le p\) holds.
\end{lemma}
\begin{proof}
Assume the columns differ. For the extreme times \(a,b\),
integration by parts gives
\[
                 H'_e(x)=\int_a^b S(t)(t+x)^{-2}\,dt.
\]
Besides the \(N\) nodes, each of the \(N-1-p\) gaps where the
vector value is unchanged gives another zero by Rolle's theorem.
The integral therefore has at least \(m-p\) distinct positive zeros.

If there are \(q\) such zeros, the nonzero step function \(S\)
must have at least \(q\) sign changes, ignoring zero intervals.
Otherwise, with \(l<q\) changes, choose one point between each
consecutive pair of opposite signs. Using any \(l+1\) of the
positive zeros \(x_i\), take a nontrivial combination of
\((t+x_i)^{-2}\) vanishing at these \(l\) points. All its zeros
there are simple and it has no other positive zero. Choose the
overall sign to match \(S\). The positive integral of their product
contradicts the choice of the \(x_i\).

For the zero count just used, a nontrivial combination of \(n\)
distinct functions \((t+x_i)^{-d}\) with integer \(d\ge1\)
has at most \(n-1\) positive zeros with multiplicity. Induct
on \(n\) simultaneously for all \(d\). Multiply by \((t+x_1)^d\),
differentiate and divide by \(d(t+x_1)^{d-1}\). The remaining
terms have exponent \(d+1\) and coefficients multiplied by
\(x_i-x_1\). Apply Rolle's theorem, handling a single nonzero
first term directly.

The integer path of \(S\) starts and ends at zero.
Its total variation is \(2(m-|S_e\cap S_1|)\).
With \(l\) sign changes and maximum absolute height \(M\), the
variation is at least \(2l+2M\). The run attaining the height
requires at least \(2M\), and every other run at least two.
Now \(l\ge m-p\) proves the result.
\end{proof}

\subsection{A disk estimate that retains the whole strip}

Use the variable
\[
       y=\log((x+b)/(x+a)),\quad
       y_i=y(\lambda_i),\quad [u,v]=[y_N,y_1],\quad
       v-u=\log\kappa .
\]
Let \(g_e\) denote the derivative of \(H_e\) in this new variable.
Using
\(x+t=(b-t+(t-a)e^y)/(e^y-1)\), the common denominator cancels,
giving
\begin{align*}
 q_y(t)&=\frac{(t-a)e^y}{b-t+(t-a)e^y},\\
 g_e(y)&=\sum_{t\in S_e}q_y(t)-\sum_{t\in S_1}q_y(t)
      =-\int_a^b S(t)\partial_t q_y(t)\,dt .
\end{align*}
This extends analytically to \(|\operatorname{Im}y|<\pi\).
For \(y=\xi+i\omega\), use
\(|A+B e^{i\omega}|\ge\cos(\omega/2)(A+B)\) for \(A,B\ge0\).
Since \(\partial_t q_y=(b-a)e^y/(b-t+(t-a)e^y)^2\)
and \(q_\xi\) increases from zero to one, Lemma~\ref{lem:sign}
gives
\begin{equation}\label{eq:strip}
            |g_e(\xi+i\omega)|\le p\sec^2(\omega/2).
\end{equation}

For any \(y_0\in[u,v]\) put
\[
 z=\phi(w)=\frac{w+w^3}{2},\qquad
 y(w)=y_0+2\log\frac{1+z}{1-z},\qquad |w|<1 .
\]
The fraction is in the right half-plane and we use the principal
branch. The polynomial ensures contact with the unit circle
only at the real endpoints. In fact
\[
 \cos\frac{\operatorname{Im}y}{2}
 =\frac{1-|z|^2}{|1-z^2|}\ge\frac{1-|z|^2}{2},\qquad
 1-|z|^2\ge1-\frac{|1+w^2|^2}{4}
                     \ge\frac{|1-w^2|^2}{4}.
\]
Consequently \(G_e(w)=(1-w^2)^4g_e(y(w))\) is bounded by \(64p\)
in the disk and \(G_e(0)=g_e(y_0)\).

Every \(y_i\) gives a distinct real zero \(w_i\in(-1,1)\)
with \(\phi(w_i)=\tanh((y_i-y_0)/4)\).
Since \(0<\phi'\le2\) on the real interval,
\[
 1-|w_i|\ge\tfrac12(1-|\phi(w_i)|)
                   \ge \tfrac12 e^{-|y_i-y_0|/2}.
\]
Dividing out the \(N\) disk factors gives the pointwise estimate
\begin{equation}\label{eq:potential}
 |g_e(y_0)|\le64p\prod_i|w_i|
 \le64p\exp\left(-\tfrac12\sum_i e^{-|y_i-y_0|/2}\right).
\end{equation}
Indeed divide by \(\prod_i (w-w_i)/(1-w_iw)\), remove the
singularities and use the maximum modulus principle on circles
of radii increasing to one. The modulus of the finite product
on these circles tends uniformly to one. If a zero is at the
origin the conclusion is immediate.

\begin{proof}[Proof of Proposition~\ref{prop:scale}]
Set \(U=N/(2\sqrt\kappa)\) and \(d_0(y)=\min(y-u,v-y)\).
All \(|y_i-y|\le\log\kappa-d_0(y)\).
Taking the maximum over the columns before integrating,
\eqref{eq:change} and \eqref{eq:potential} give
\begin{align*}
 p\sigma_K
 &\le\int_u^v \max_e |g_e(y)|\,dy\\
 &\le128p\int_0^{(\log\kappa)/2}\!\exp(-Ue^{t/2})\,dt
 \le256p\int_U^\infty \frac{e^{-s}}s\,ds
 \le256p\,e^{-U}/U .
\end{align*}
Cancel \(p>0\). If \(U\ge1\), then \(U\le\log(256/\sigma_K)\).
Otherwise one is an upper bound on \(U\). This proves the claim.
\end{proof}

It follows already that a fixed nondegenerate compact
positive time window supports feasible asynchronous designs of
minimum size for unboundedly many \(N\) on a
fixed block if and only if \(\dd\) contains a nonconstant vector.
This allows the rate sets to vary.

\subsection{A weighted bound on all feasible prefixes}

For any \(c>0\) no larger than all rates, put
\(t_i=\tfrac12\log(\lambda_i/c)\). The change
from \(t\) to \(y\) has absolute derivative
\(2x(b-a)/((x+a)(x+b))\le2\). Therefore, before bounding
the exponent by the extreme distances, \eqref{eq:change} and
\eqref{eq:potential} imply
\begin{equation}\label{eq:obsineq}
 \frac{\sigma_K}{128}\le
 \int_{\min_i t_i}^{\max_i t_i}
       \exp\left(-\tfrac12\sum_{i=1}^N e^{-|t-t_i|}\right)dt .
\end{equation}
This bound is independent of the entire time table.

For a strictly increasing infinite list let \(\mathcal I\) be
the set of lengths at which a prefix admits a feasible
asynchronous minimum-size design. With \(c=\lambda_1\) we claim
\begin{equation}\label{eq:prefix}
                 \sum_{N\in\mathcal I}\sqrt{\lambda_1/\lambda_N}
                        \le 256/\sigma_K .
\end{equation}
For a finite truncation at \(M\), weight \eqref{eq:obsineq} by
\(a_N=e^{-t_N}\) and sum. At fixed \(t\ge0\) only terms with
\(t_N\ge t\) contribute. If there is such a term take the first
index \(j\) with \(t_j\ge t\) and use
\[
 \sum_{i\le N}e^{-|t-t_i|}\ge e^t\sum_{i=j}^N a_i .
\]
Writing \(V_N=\sum_{i=j}^N a_i,\ V_{j-1}=0\), the weighted sum
of the integrands is at most
\[
 \sum_{N=j}^M a_N e^{-e^t V_N/2}
 \le\sum_{N=j}^M\int_{V_{N-1}}^{V_N}e^{-e^t z/2}\,dz
 \le2 e^{-t}.
\]
Integrate and let \(M\to\infty\) to obtain \eqref{eq:prefix}.
This proves necessity in Theorem~\ref{thm:series}.
For instance if \(\lambda_i=i^2\), even the admissible lengths
must have summable reciprocals.

\section{The first asynchronous discrete example}\label{sec:seed}

This section constructs a single three-dimensional cone to which
all subsequent existence theorems apply. The group parameter is
chosen once.

\subsection{The cone and its exact boundary}

Use \(\Kdel\) in \eqref{eq:orbit}. On the section \(w=1\)
write \(u=e^{r+\theta},\ v=e^{r-\theta}\). With
\(d_\Delta(\theta)=\dist(\theta,\Grid)\), set
\begin{equation}\label{eq:psi}
 \psi_\Delta(\theta)
     =\log\cosh(\Delta/2)
                   -\log\cosh(\Delta/2-d_\Delta(\theta)).
\end{equation}
The section consists exactly of the points \(r\ge\psi_\Delta(\theta)\).
Indeed the line through two consecutive generators has equation
\[
 e^{-(k+1/2)\Delta}u+e^{(k+1/2)\Delta}v=2\cosh(\Delta/2).
\]
All other generators lie on the side with larger left-hand side.
For a given direction \(\theta\), the tightest line is the one
whose midpoint parameter is nearest. The ray meets the segment
between those generators. Moving farther out adds nonnegative
multiples of the first two coordinate axes. This proves the formula.
In particular \(\psi_\Delta\ge0\), with zeros exactly on \(\Grid\),
and it has Lipschitz constant at most
\(\tanh(\Delta/2)<\min(1,\Delta/2)\).

A positive diagonal matrix normalized to \(\Diag(u,v,1)\) preserves
\(\Kdel\) exactly when \((u,v,1)\in\Kdel\). Necessity follows by
testing the zeroth generator. For sufficiency use invariance of
\eqref{eq:psi} under \(\theta\mapsto\theta+k\Delta\), then take
the closed conic hull. If the inverse also preserves the cone,
both \(r\) and \(-r\) must be nonnegative. Thus \(r=0\) and
\(\theta\in\Grid\), proving the group assertion of
Theorem~\ref{thm:st}(4).

\begin{figure}[ht]
\centering
\includegraphics[width=.97\linewidth]{cone.pdf}
\caption{Left, part of the section \(w=1\). The boundary joins
consecutive orbit points. Right, minimum \(r\) as a function of
\(\theta\). A visible spacing is used here. The construction
takes a sufficiently small fixed spacing.}
\label{fig:cone}
\end{figure}

\subsection{What must be interpolated}

Use the coordinate \(z=2(x-1)/(x+1)\), which maps the positive
rate axis onto \((-2,2)\). We say that a polynomial \(D\) of
degree at most \(m\) realizes a time table if
\begin{equation}\label{eq:lift}
               (x+1)^m D\left(2\frac{x-1}{x+1}\right)
\end{equation}
has degree \(m\), positive leading coefficient and \(m\) distinct
negative roots. This condition is open in the coefficients,
by sign changes on disjoint negative intervals. Each such \(D\)
is positive on \([-2,2]\). A time equal to one gives a constant
factor in the \(z\) variable. The degree in \eqref{eq:lift}
is the one that matters.

Take three realizing polynomials \(P_+,P_-,D\) with the same
\(m\), and set \(f_\pm=P_\pm/D\). At every original rate written
as \(z_i\), require
\begin{equation}\label{eq:jet}
 f_+(z_i)=e^{l_i\Delta},\qquad f_-(z_i)=e^{-l_i\Delta},
                \qquad f_\pm'(z_i)=0,\qquad l_i\in\mathbb Z .
\end{equation}
Since the two node values form a diagonal automorphism together
with one in the third position, \eqref{eq:pres} amounts to
preservation by \(\Diag(1/f_+,1/f_-,1)\) at every \(z\).
Equivalently, using continuous limits at the endpoints,
\begin{align}
 r&=-\tfrac12\log(f_+f_-),\qquad
 \theta=\tfrac12\log(f_-/f_+),\notag\\
 \marg(f_+,f_-)&= r-\psi_\Delta(\theta)\ge0
                      \qquad(-2\le z\le2).\label{eq:margin}
\end{align}

We use two elementary facts about this margin.
It is Lipschitz as a function of \(f_+,f_-\) on any compact
positive rectangle. Also, if \(b_\pm=e^{\pm l\Delta}\) for an
integer \(l\) and \(f_\pm\le b_\pm\), then
\begin{equation}\label{eq:dom}
       \marg(f_+,f_-)\ge\min\{\log(b_+/f_+),\log(b_-/f_-)\}.
\end{equation}
In fact \(r\) is the average of these two logarithms, and
\(\theta\) differs from the lattice point \(-l\Delta\) by
half their difference. Use the Lipschitz constant one.

\subsection{Four nodes suffice}

Take the four \(z\)-coordinates, numerical labels and vanishing
polynomial
\[
 (z_i)=(-1,-3/4,3/4,1),\quad
 (k_i)=(-8/9,-1,1,8/9),\qquad A(z)=\prod_i(z-z_i).
\]
These correspond to the rate set
\(\rates_0=\{1/3,5/11,11/5,3\}\).
For a positive polynomial \(D\) of degree at most seven, denote
by \(H_D(b)\) the polynomial of degree at most seven with values
\(b_i D(z_i)\) and derivatives \(b_i D'(z_i)\) at the four nodes.
Put \(h=H_D(k)/D\) and \(v=H_D(k^2)/D\), using componentwise
squares.

First set \(D=1\) for an algebraic calculation. Direct interpolation
gives
\begin{align*}
 h(z)&=(13500z+13036z^3-37760z^5+19456z^7)/9261,\\
 v(z)&=(-25920+235008z^2-326400z^4+139264z^6)/27783.
\end{align*}
In particular
\begin{equation}\label{eq:cubic}
 \frac{h^2-v}{A^2}=\frac{4096}{85766121}P(z^2),\qquad
 P(s)=61740-76151s-69920s^2+92416s^3 .
\end{equation}
With \(t=s-5/6\),
\[
 P(s)=173165/54-151t+t^2(161120+92416t)>3206
                       \quad(s\ge0),
\]
as the quadratic coefficient in parentheses exceeds \(84000\)
and one can complete the square.

The constant polynomial would give a repeated root at \(-1\).
Instead take seven distinct times sufficiently close to one and
use their realizing polynomial, scaled to be close to one. For
example use the product of
\(((2+z)+t_l(2-z))/4\) over these times. The numerator
\(H_D(k)^2-H_D(k^2)D\) is always divisible by \(A^2\).
After division its coefficients vary continuously, so the strictly
positive lower bound for \((h^2-v)/A^2\) persists on \([-2,2]\),
including the removable values. Fix this choice of \(D\).

Choose small \(\epsilon>0\) and define
\[
                 P_\pm=H_D((e^{\pm\epsilon k_i})_i).
\]
They both realize time tables by openness at \(P_\pm=D\).
Their ratios satisfy
\(f_\pm=1\pm\epsilon h+\epsilon^2 v/2+O(\epsilon^3)\).
Choose \(\Delta=\epsilon/M\) with \(M\) a positive multiple of nine.
The node conditions \eqref{eq:jet} hold with \(l_i=M k_i\).
There exist constants \(c_0,C_0>0\) independent of \(M\) such
that on the whole closed interval
\begin{equation}\label{eq:baseest}
              r\ge c_0\epsilon^2 A^2,\qquad
              d_\Delta(\theta)\le C_0\epsilon A^2 .
\end{equation}
For the first inequality expand \((D^2-P_+P_-)/A^2\).
This is a polynomial for every parameter value. Its leading term
in \(\epsilon\) is \(\epsilon^2 D^2(h^2-v)/A^2\) and the remainder
is uniform after division, by coefficientwise analyticity.
Use \(-\log x\ge1-x\).
For the second inequality, \(\theta\) takes lattice values with
zero derivatives at the nodes and has uniformly \(O(\epsilon)\)
second derivative. Apply Taylor's theorem near each node and
use \(\theta=O(\epsilon)\) away from them.

First fix \(\epsilon\), then \(M\) sufficiently large. The
Lipschitz bound \(\Delta/2\) and \eqref{eq:baseest} give
\begin{equation}\label{eq:base}
                      \marg(f_+,f_-)\ge c_0\epsilon^2 A^2/2 .
\end{equation}
We also require \(r(\pm2)>\Delta/2\). At either endpoint there
is then a pair of lattice values strictly above both ratios.
More precisely choose integers \(l_L,l_R\) by rounding
\(-\theta(-2)/\Delta\) and \(-\theta(2)/\Delta\), and put
\[
 c_\pm=e^{\pm l_L\Delta},\quad b_\pm=e^{\pm l_R\Delta},\qquad
                      f_\pm(-2)<c_\pm,\quad f_\pm(2)<b_\pm .
\]
We keep this single cone and these endpoint values from now on.
The four original labels are not constant, so at least two
columns have different time sets. This proves the four-rate case.

\section{Controlling both endpoints}\label{sec:templates}

This section prepares a family of bounded-degree templates. The
next one inserts an arbitrary finite batch of rates.
The two endpoints are used only for interpolation. No design
includes the zero or infinite rate.

\begin{theorem}[Insertion of a finite batch]\label{thm:batch}
Keep the fixed cone and the four original nodes of
Section~\ref{sec:seed}. There exist \(\eta,\epsilon_*,c,C>0\)
with the following property. In addition to those four nodes,
one may prescribe, simultaneously,
\begin{enumerate}
 \item up to three distinct nodes \(-2+v_i\) with
              \(0<v_i\le\eta\),
 \item any finite number of distinct nodes \(2-d_i\) with
              \(d_i>0\) and \(\sum_i\sqrt{d_i}\le\epsilon_*\).
\end{enumerate}
The nodes are in the \(z\) variable. For their total number
\(N\), there is an asynchronous minimum-size Stieltjes design
with positive error tolerance and all actual times in \([c,CN^2]\).
The constants are independent of the spacings between the new nodes.
\end{theorem}

Taking the first batch empty and adding as many points as desired
in the second will complete Theorem~\ref{thm:st}.
Allowing up to three on the left will handle an incomplete
group of four in a nested construction. Any fixed upper bound
on the first batch could be used with adjusted constants.

\paragraph{Root bookkeeping.}
A template consists of three polynomials realizing time tables
in the sense of \eqref{eq:lift}, satisfying the node constraints
and a quantitative bound on \(\marg\).
If its degree parameter increases by two, the proof will keep
the old negative roots in fixed disjoint sign-change intervals
and locate two new ones by a separate calculation. Disjointness
is required only within a column. In the compact coordinate,
\(z=-2-s\) corresponds to \(x=-s/(4+s)\), and \(z=2+s\) to
\(x=-1-4/s\), for \(s>0\). Thus roots near the outer sides of
the two endpoints give times near zero and infinity, respectively.

\subsection{A repeated contact on the left}

Write \(s_0=z+2\) throughout the left-endpoint construction. For \(p=0,1,2,3\) we
first construct auxiliary templates \(D_p,P_{\pm,p}\) with
degree parameter \(m_0=7+2p\) such that
\begin{equation}\label{eq:leftjet}
 P_{\pm,p}=c_\pm D_p+s_0^{2p}Q_{\pm,p},\qquad
       \deg Q_{\pm,p}\le7,\qquad Q_{\pm,p}(-2)<0 .
\end{equation}
They retain the four original values and derivatives, the margin
is at least a positive constant times \(A^2 s_0^{2p}\) on the
full closed interval, and \(P_{\pm,p}(2)/D_p(2)<b_\pm\).

At \(p=0\) take the four-node construction. To pass from \(p\)
to \(p+1\), set
\[
 J_\alpha=(s_0+\alpha)(s_0+2\alpha),\qquad D_{p+1}=D_p J_\alpha ,
\]
with \(\alpha>0\) small. For \(Q_{\pm,p+1}\) use the polynomial
of degree at most seven matching the values and derivatives
of \(Q_{\pm,p}J_\alpha/s_0^2\) at the four original nodes.
Define \(P_{\pm,p+1}\) by \eqref{eq:leftjet}. The ratios at
the old nodes and their derivatives are unchanged.
The new \(Q\)'s converge coefficientwise to the old ones.
In particular they remain strictly negative on a fixed neighborhood
of \(-2\).

To check the roots, as \(\alpha\downarrow0\) each new lifted
polynomial tends to the old lifted polynomial times \(16x^2\),
since \((x+1)^2 s_0^2=16x^2\). This preserves the old simple
negative roots in sign-change intervals separated from zero.
The two new roots of \(D_{p+1}\) are explicit.
Each \(P_{\pm,p+1}\) is positive at \(s_0=0\), negative at
\(s_0=-\alpha\), and positive at \(s_0=-T\alpha\) for a
sufficiently large fixed \(T\) and then small \(\alpha\).
For \(p\ge1\) the last value divided by \(\alpha^2\) tends to
\(c_\pm D_p(-2)(T-1)(T-2)>0\). For \(p=0\) the limit is
\[
 P_{\pm,0}(-2)T^2-3c_\pm D_0(-2)T+2c_\pm D_0(-2),
\]
again positive for large \(T\). The two additional roots approach
zero from the negative side in the original variable. The degree
count proves simplicity of all roots. Positivity at any one
positive argument then gives the sign of the leading coefficient.

Near \(-2\) the strict negativity of \(Q_{\pm,p+1}\) gives
a margin at least a positive constant times \(s_0^{2p+2}\)
by \eqref{eq:dom}. Away from this fixed neighborhood the errors
in the ratios and their first two derivatives are \(O(\alpha)\).
The ratios and their derivatives agree at the four old nodes.
The errors in the values are therefore \(O(\alpha) A^2\), by
Taylor's theorem near the nodes and a fixed lower bound on
\(|A|\) elsewhere. The margin persists by its Lipschitz bound,
as do the strict comparisons at \(2\). Fix a small positive
\(\alpha\) before each subsequent step. Only three steps are needed.

\subsection{Separating the prescribed left nodes}

For a fixed \(p\) replace \(s_0^{2p}\) in \eqref{eq:leftjet}
by \(B_v^2\) with
\[
                    B_v(z)=\prod_{i=1}^p(z+2-v_i).
\]
Keep \(D_p\) and replace each \(Q_{\pm,p}\) by the degree
at most seven polynomial interpolating
\(s_0^{2p}Q_{\pm,p}/B_v^2\) in value and derivative at the
four original nodes. Denote the resulting polynomials
by \(D,P_\pm\), and put \(A_v=A B_v\).
The new ratios take the constant pair \(c_\pm\) with derivative
zero at all prescribed left nodes.

As all \(v_i\to0\) the interpolants converge coefficientwise,
independently of their mutual separation. The negative roots
remain in fixed sign-change intervals and the strict endpoint
inequalities at \(2\) persist. On a fixed left neighborhood the
new \(Q\)'s are still strictly negative, giving a margin bounded
below by a constant times \(B_v^2\). Away from it the perturbation
is uniformly \(o(1)A^2\), again by equality of the four old jets.
Thus throughout a sufficiently small closed parameter box
\(0\le v_i\le\eta\) we have
\begin{equation}\label{eq:marginleft}
                  \marg(P_+/D,P_-/D)\ge c_2 A_v^2,\qquad c_2>0 .
\end{equation}
All bounds include the limiting cases of coincident nodes.
Only distinct, strictly interior nodes are used in actual designs.
If the right batch is empty, we are done.

\subsection{A double contact on the right}

Write \(y=z-2\). With a small \(\alpha>0\) form
\begin{align}
 J_\alpha&=(y-\alpha)(y-2\alpha),\qquad D_*=D J_\alpha,\notag\\
 P_{\pm,*}
     &=P_\pm J_\alpha+A_v^2(C_\pm+L_\pm y)
       = b_\pm D_*+y^2 Q_{\pm,*}.\label{eq:rightjet}
\end{align}
Choose \(C_\pm,L_\pm\) as the value and first derivative at
\(z=2\) of \((b_\pm D-P_\pm)J_\alpha/A_v^2\).
This gives the second equality and preserves the old ratios and
their first derivatives. The new degree parameter is \(m_0+2\)
and \(\deg Q_{\pm,*}\le m_0\). Because \(A_v(2)\) is uniformly
separated from zero, \(C_\pm=O(\alpha^2), L_\pm=O(\alpha)\).

The lifted polynomials tend to \(16\) times their old versions,
so their old negative roots persist. For the remaining two
of each \(P_{\pm,*}\), put \(p_0=P_\pm(2)>0\) and
\(B_0=b_\pm D(2)>p_0\). For a fixed real \(w\), substitution gives
\[
        \alpha^{-2}P_{\pm,*}(2+\alpha w)
                \longrightarrow p_0 w^2-3 B_0 w+2B_0.
\]
This limit is positive at zero, negative at one and positive
at a sufficiently large fixed \(w\). The two new roots give
negative \(x\)'s tending to minus infinity. The additional roots
of \(D_*\) are explicit. This accounts for all roots with the
correct signs, including positivity on \([-2,2]\). Indeed at \(z=2\) we have
\(D_*(2)=2\alpha^2D(2)>0\) and \(P_{\pm,*}(2)=b_\pm D_*(2)>0\),
which give the signs of the lifted leading coefficients.

Here the order in which neighborhoods are chosen matters.
First, \(Q_{\pm,*}\) converge coefficientwise to
\(P_\pm-b_\pm D\). Fix a neighborhood \(|y|\le\eta_0\) free of
old nodes on which these \(Q\)'s are uniformly strictly negative
for small \(\alpha\). Use the perturbation estimate
\(O(\alpha) A_v^2\) for the ratios only where \(y\le-\eta_0\).
Choose and fix \(\alpha\) to retain the roots and the margin
on this far region. Then choose \(0<\eta_1<\min(\eta_0,\alpha/2)\)
so that \(D_*>0\) also on \(|y|\le\eta_1\). On the intermediate
band \(-\eta_0\le y\le-\eta_1\) both ratios are strictly below
their endpoint values \(b_\pm\), by \eqref{eq:rightjet}.
They give a strictly positive margin there by \eqref{eq:dom}.

All sign tests and strict bounds may be made uniform first at
\(v_i=0\) and then by shrinking the closed box of left offsets.
The bounds containing \(A_v^2\) follow from the displayed
factorization on this whole box, including its diagonals.
Choose a common positive \(\eta_1\) no larger than the four radii
obtained for \(p=0,1,2,3\). Any added closed strip stays away
from \(y=0\). On it the two ratios remain strictly below their
lattice values, uniformly over the closed box of left offsets.
Since \(A_v^2\) is uniformly bounded there, we can take a new
common margin constant on the enlarged intervals. This gives
the following uniform data for the templates.
\begin{itemize}
\item fixed negative intervals for each of the \(9+2p\) old
      simple roots, separately for each column,
\item \(D_*\) bounded below by a positive constant and
      \(Q_{\pm,*}\) bounded above by a negative constant on
      \(|y|\le\eta_1\),
\item margin at least \(c_3 A_v^2\) on
      \([-2,2-\eta_1]\) for \(c_3>0\).
\end{itemize}
The endpoint contact is auxiliary. The next section replaces it
by the given finite batch of real nodes.

\section{Placing an arbitrary finite batch}\label{sec:batch}

Suppose the right batch in Theorem~\ref{thm:batch} has \(k+1\)
members, \(k\ge0\). Write the nodes as \(z_i=2-d_i\). We will
insert \(2k\) roots in each column in addition to those of the
last template. The main difficulty is keeping all of them
real while controlling the largest time. A product with roots
at reciprocal squares provides enough space, after a deformation
that depends on the given nodes.

\subsection{A finite product estimate}

For \(x_l=l+1/2,\ 0\le l\le k\), put
\[
                        B_k(x)=\prod_{j=1}^k|1-x^2/j^2|.
\]
\begin{lemma}\label{lem:prod}
For each such half-integer \(x=x_l\),
\[
                     B_k(x)\ge\frac{\exp(x^2/(k+1))}{4x}.
\]
\end{lemma}
\begin{proof}
For fixed positive half-integer \(x\), the products \(B_n(x)\)
eventually decrease. At \(x=1/2\) their limit is at least
\(1-\frac14\sum_{j\ge1}j^{-2}\ge1/2\) by integral comparison.
Cancellation gives
\[
 \frac{B_n(x+1)}{B_n(x)}=
               \frac{x(n+x+1)}{(x+1)|n-x|}
                      \longrightarrow \frac{x}{x+1}.
\]
Thus the limiting product is at least \(1/(4x)\) for each fixed
positive half-integer. Since \(x<k+1\), the tail beyond \(k\) is at
most \(\exp(-x^2\sum_{j>k}j^{-2})\le\exp(-x^2/(k+1))\).
Dividing proves the bound, including \(k=0\).
\end{proof}

\paragraph{Deforming the root locations.}
Let \(c_0=(\log 2)/(32\pi)\). With a fixed small parameter
\(\rho>0\), to be selected below, assume
\begin{equation}\label{eq:smallmass}
                  \sum_i\sqrt{d_i/\rho}\le c_0 .
\end{equation}
Define for \(x\ge0\)
\[
 L(x)=\sum_i\log(1+4d_i x^2/\rho),\qquad
 \omega(x)=16\int_0^x L(u)u^{-2}\,du,\qquad
 \tau(x)=x e^{\omega(x)}.
\]
The integrand has a removable value at zero. Integration by parts
gives \(\int_0^\infty u^{-2}\log(1+a^2u^2)\,du=\pi a\)
for \(a>0\). Thus \(\omega(\infty)\le\log2\),
\(\tau\) is strictly increasing and \(x\le\tau(x)\le2x\).
Put
\[
 s_j=\rho/\tau(j)^2\quad(1\le j\le k),\qquad
 t_l=\rho/\tau(x_l)^2\quad(0\le l\le k).
\]
When \(k>0\) these auxiliary positions in \(y=z-2\) satisfy
\(t_0>s_1>t_1>\dots>s_k>t_k>0\). For \(k=0\) there is just
\(t_0\), and an empty product equals one. Write
\[
   E_0(y)=\prod_{j=1}^k(y-s_j)^2,\qquad
   W(y)=\prod_{i=1}^{k+1}(y+d_i)^2.
\]

\begin{lemma}\label{lem:prodW}
There is an absolute constant \(C_1\) for which
\[
                \frac{W(t_l)}{E_0(t_l)}\le C_1\rho^2
                              \qquad (0\le l\le k).
\]
\end{lemma}
\begin{proof}
Write \(x=x_l\). Since \(\omega\) is increasing, each
\(|1-(\tau(x)/\tau(j))^2|\) is at least \(|1-x^2/j^2|\).
When \(j\le x/2\), the ratio of these quantities is at least
\(\exp(2(\omega(x)-\omega(j)))\). For \(x\ge2\) there are at
least \(x/4\) such \(j\), and hence
\begin{align*}
 \log\prod_{j=1}^k
 \frac{|1-(\tau(x)/\tau(j))^2|}{|1-x^2/j^2|}
 &\ge \tfrac{x}{2}(\omega(x)-\omega(x/2))\\
 &\ge 8L(x/2)\ge2L(x).
\end{align*}
The last inequality is concavity of the logarithm. On the other
hand \(\sum_i\log(1+d_i/t_l)\le L(x)\).
After taking out the powers of \(t_l\), Lemma~\ref{lem:prod} gives
\[
 \frac{W(t_l)}{E_0(t_l)}
   \le t_l^2 e^{2L(x)} (4x)^2 e^{-4L(x)}
   \le 16\rho^2/x^2 .
\]
For \(x=1/2,3/2\), use just the termwise comparison and
\(L(x)\le4x^2 c_0^2\). Thus \(C_1=64 e^{18c_0^2}\) suffices.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=.98\linewidth]{signs.pdf}
\caption{The positive \(y\) axis is outside the physical rate
interval. Each gap contains two roots of \(E\). The test signs
of each \(P_\pm\) in that gap force two real roots of its own.
The horizontal spacing is schematic.}
\label{fig:signs}
\end{figure}

\subsection{Recovering actual measurements}

\begin{proof}[Proof of Theorem~\ref{thm:batch}]
The case with no right batch was settled in
Section~\ref{sec:templates}. Otherwise, split each repeated
root \(s_j\) of \(E_0\) into two distinct points in
\[
                  (t_j,t_{j-1})\cap(s_j/2,2s_j).
\]
Denote the resulting monic polynomial by \(E\).
Choose the splitting sufficiently small for the finite set of
tests \(E(t_l)\ge E_0(t_l)/2\) to hold simultaneously.
No common separation of these split pairs over all \(k\) is
required.

Use the final three polynomials
\begin{equation}\label{eq:final}
       D=D_* E,\qquad
       P_\pm=b_\pm D_* E+W Q_\pm ,
\end{equation}
where \(E,W\) are evaluated at \(y=z-2\).
The polynomial \(Q_\pm\) of degree at most \(7+2p\) interpolates
\[
                y^2Q_{\pm,*} E/W
\]
in value and first derivative at the four original nodes and all
\(p\) left nodes. These \(4+p\) nodes are distinct.
All original ratios and first derivatives are retained. At the
\(k+1\) new nodes the ratios take the values \(b_\pm\) with
derivative zero. The degree bound in \eqref{eq:final} is
\(9+2p+2k=2(4+p+k+1)-1\), as required.

\paragraph{Uniform control away from the endpoint.}
The sums of the \(d_i\) and of the split root locations are
bounded respectively by \(c_0^2\rho\) and \(8\rho\).
On each fixed compact real interval separated from \(y=0\),
the ratio \(W/E\) differs from \(y^2\) by \(O(\rho)\), together
with any fixed number of derivatives. Indeed after removing
a factor of \(y\) from every linear term, sum the bounds for the
logarithms of the normalized factors and their derivatives, using the two bounds on the
sums of offsets. The same estimate applies to \(y^2 E/W-1\).
All constants are independent of the batch size.

It follows that \(Q_\pm-Q_{\pm,*}=O(\rho)\) coefficientwise,
uniformly even as the left nodes approach one another. To see
this use Newton interpolation on the difference between the data
function and \(Q_{\pm,*}\). Every divided difference of order
\(j\) is bounded by the supremum of the \(j\)-th derivative
divided by \(j!\), including repeated nodes by continuity.
This follows by applying Rolle's theorem to the interpolation
error with multiplicities. The degree is bounded by thirteen and
the nodes remain in a fixed interval.

Let \(\mathcal I\) be Hermite interpolation at the \(4+p\) retained
nodes, and \(G=(y^2 E/W-1)Q_{\pm,*}\). Then
\[
  Q_\pm-Q_{\pm,*}=\mathcal I G,\qquad
  \frac{P_\pm}{D}-\frac{P_{\pm,*}}{D_*}
             =\frac{W}{E D_*}(\mathcal I G-G).
\]
On \([-2,2-\eta_1]\) the prefactor is uniformly bounded. With
\(q=2(4+p)\) the interpolation remainder is at most
\(\norm{G^{(q)}}_\infty A_v^2/q!=O(\rho) A_v^2\), with no
spacing factor. The old ratios
are bounded away from zero here. The Lipschitz property in
\eqref{eq:margin} and the uniform margin \(c_3 A_v^2\)
now preserve the inequality for sufficiently small \(\rho\).

The old \(9+2p\) roots in each column persist in their fixed
negative intervals. For their endpoints avoid \(x=-1\), so \(y\)
is finite and nonzero. Divide \eqref{eq:final} by \(E>0\) at
those endpoints and apply the same compact-set estimate.
In the lift \eqref{eq:lift} the extra factor \((x+1)^{2k}\)
is strictly positive there, so the endpoint signs persist.

\paragraph{Real roots and the remaining interval.}
For all sufficiently small \(\rho\) there are fixed constants
\(c_4,M>0\) with
\[
       D_*\ge c_4,\qquad -M\le Q_\pm<0
                                \qquad(|y|\le\eta_1).
\]
Choose \(\rho\) small enough that \(4\rho<\eta_1\) and
\(2 C_1\rho^2 M<c_4\min(b_+,b_-)\).
At every \(t_l\), \(E>0\) and
\[
                P_\pm/E=b_\pm D_*+(W/E)Q_\pm>0
\]
by Lemma~\ref{lem:prodW} and the splitting condition.
At the roots of \(E\), \(W>0\) and \(P_\pm<0\).
Thus when \(k>0\) each of the \(k\) intervening gaps has two
distinct roots of each \(P_\pm\). The roots of \(D\) are
explicit. All \(2k\) new roots per column lie at \(y\in(t_k,t_0)\),
so in the lifted variable \(x=-1-4/y\) they are negative
and separated from the old root intervals by taking \(\rho\)
sufficiently small. For \(k=0\) there are just the old nine plus
\(2p\) roots in each column. The degree bound is now exhausted
in every case. The polynomials are positive at \(z=2-\eta_1\),
and all lifted roots are negative. This gives positive leading
coefficients and positivity throughout \([-2,2]\).

On \(-\eta_1\le y\le0\) we have \(E>0,\ W\ge0\) and \(Q_\pm<0\).
Thus \(0<P_\pm/D\le b_\pm\), which proves the margin condition
by \eqref{eq:dom}. All positive rates are covered. The original
labels force asynchrony.

Every smallness requirement on \(\rho\) depends only on the
templates. After fixing it take \(\epsilon_*=c_0\sqrt\rho\).
After the specified deformation, only the splitting of the
finitely many repeated roots depends on a possible small gap.
The actual times from the old root intervals stay in a fixed
compact positive interval. The additional times when \(k>0\)
are bounded below by one and above by
\[
                 1+4/t_k\le 1+16(k+1/2)^2/\rho .
\]
This proves the claim.
\end{proof}

\paragraph{Two consequences.}
First, Theorem~\ref{thm:st}(4) follows by taking any desired
number \(q\ge1\) of distinct offsets
\(\epsilon_*^2/(4q^2)<d_i<\epsilon_*^2/(2q^2)\) and no left
nodes. This already gives an upper bound \(16q^2/\epsilon_*^2\)
on the new rates.
Second, for the converse of Theorem~\ref{thm:series} choose
\[
           M>\max\left\{3/r_1,\
              4\left(\sum_i r_i^{-1/2}\right)^2/\epsilon_*^2\right\}.
\]
For the rates \(Mr_i\) the offsets are \(d_i=4/(1+Mr_i)\).
Their square roots sum to at most \(\epsilon_*\) even over
the infinite list, so every finite prefix gives a design.
The time constants come from the templates alone.

\section{Nested rate sets}\label{sec:nested}

We now prove the upper bound of Theorem~\ref{thm:quadratic} and
characterize which ordered lists can be embedded at this scale.
The transformation \(x\mapsto X/x,\ t\mapsto X/t\) with \(X>0\)
preserves feasibility. Indeed, in the polynomial representation
in the original variable,
\begin{equation}\label{eq:recip}
 \prod_{t\in S_e}(x+X/t)
   =\frac{x^m}{\prod_{t\in S_e}t}\,
                          D_e(X/x).
\end{equation}
In \eqref{eq:pres} the column constants cancel and the remaining
factor is a common positive scalar. This statement concerns
existence of a positive tolerance. No uniform tolerance or
preservation of masses by an inverse integral transform is needed.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:quadratic}]
Take a large integer \(L>3\) and a large \(\mu>6\), to be
fixed below. Put \(X_j=\mu L^{2j}\) for \(j\ge0\).
The \(j\)-th group of four rates is
\[
                         \{X_j/u:u\in\rates_0\}.
\]
Also take any sequence of distinct additional rates in \((1,2)\).
The groups are pairwise disjoint and lie above two.
Start with group zero. Each time group \(j\) is complete there
are \(4L^j\) rates. Extend by the additional rates, one at a time,
until there are \(4L^{j+1}-4\). Then add the four members of
group \(j+1\) successively. This prescribes all the nested sets.

For \(4L^j\le N<4L^{j+1}\) use the auxiliary rate
\(\tilde x=X_j/x\). Group \(j\) becomes precisely \(\rates_0\).
The next group, if present, has at most three members, with
auxiliary rates \(u/L^2\). Their left endpoint distances in
the compact coordinate are at most \(12/L^2\).
Earlier groups and the additional points are on the right.
For group \(i<j\) the auxiliary rates are \(u L^{2(j-i)}\),
so their square roots of right endpoint distances sum to at
most \(8\sqrt3 L^{-(j-i)}\). Each additional point contributes
at most \(2\sqrt2/\sqrt{X_j}\). The total over the right batch
thus satisfies
\[
              \sum\sqrt{d_i}\le
                 \frac{8\sqrt3}{L-1}+\frac{8\sqrt2 L}{\sqrt\mu}.
\]
Choose \(L\) so that the left distances satisfy
Theorem~\ref{thm:batch} and the first term is below
\(\epsilon_*/2\), then choose \(\mu\) to make the second term
smaller than \(\epsilon_*/2\). Both choices are permanent.

The auxiliary times belong to \([c_1,C_1N^2]\).
By \eqref{eq:recip} use \(t=X_j/\tilde t\) for the actual times.
They are bounded below by \(\mu/(16C_1L^2)\) and above by
\(\mu N^2/(16c_1)\). All actual rates are between one and
\(3\mu L^2N^2/16\). This proves the required bounds.
\end{proof}

\subsection{A criterion allowing a logarithmic number of insertions}

\begin{theorem}\label{thm:embed}
Let \(r_i\ge c_*>0\) be any sequence of distinct rates in a
specified order. For the fixed example cone it can be embedded,
in order, in a sequence with the conclusion of
Theorem~\ref{thm:quadratic}, inserting only \(O(\log N)\)
extra rates in the first \(N\) terms, if and only if
\begin{equation}\label{eq:means}
                   \sup_n \frac1n\sum_{i=1}^n\sqrt{r_i}<\infty .
\end{equation}
For the necessity direction any fixed coordinate-indecomposable
cone with discrete diagonal symmetries modulo scalars suffices.
\end{theorem}
\begin{proof}
First let \(\xi_i\) be the entire extended sequence in order of
insertion, including the added terms. It has
\(c\le\xi_i\le c A^2 i^2\) for some \(c>0,\ A>1\). Write
\(t_i=\log\sqrt{\xi_i/c}\), \(U_N=\log(AN)\) and
\(F_N(t)=\sum_{i\le N}e^{-|t-t_i|}\).
The integral in \eqref{eq:obsineq}, enlarged to \([0,U_N]\),
has a positive lower bound. Yet
\[
 F_N(t)\ge N e^{-\max(t,U_N-t)}
                  =A^{-1}e^{\min(t,U_N-t)} .
\]
Split this interval into halves and on each half use \(s\)
for distance from the nearer endpoint. Extend the integrand by
zero beyond \(U_N/2\). Both resulting functions are dominated
by the integrable \(\exp(-e^s/(2A))\).
At fixed \(s\ge0\) we have
\begin{align*}
 F_N(s)&\ge e^{-s}\sum_{i\le N}e^{-t_i}
              \ge \frac{e^{-s}}A\sum_{i\le N}\frac1i\ \longrightarrow\infty,\\
 F_N(U_N-s)&\ge \frac{e^{-s}}{AN\sqrt c}
                         \sum_{i\le N}\sqrt{\xi_i}.
\end{align*}
If the square-root means were unbounded, a subsequence would
make both integrals tend to zero by dominated convergence.
Thus \(\sum_{i\le N}\sqrt{\xi_i}=O(N)\).
The shortest prefix including the first \(n\) prescribed entries
has length \(N=n+O(\log N)=O(n)\), giving \eqref{eq:means}.

Conversely suppose the means are bounded by \(M\).
In the preceding construction replace the additional rates in
\((1,2)\) by \(r_i\) in their given order. Choose \(L\) as
before. The contribution of these prescribed rates to the right
batch at stage \(j\) is at most
\[
 \sum_{i=1}^n\sqrt{\frac{4r_i}{X_j+r_i}}
       \le \frac{2Mn}{\sqrt{X_j}}
       \le \frac{8M L}{\sqrt\mu}.
\]
Choose \(\mu\) large enough, avoiding the countable set
\(\{u r_i L^{-2j}:u\in\rates_0,\ i\ge1,\ j\ge0\}\)
to prevent collisions. Each \(r_i\le M^2 i^2\), and all
rates have a common positive lower bound. The remaining estimates
are the same. Only the groups of four are inserted, totaling
\(O(\log N)\) points.
\end{proof}

In fact the maximum must change order \(\log N\) times in any
such chain. Write \(M_i=\max_{l\le i}\xi_l\).
The lower bound in Proposition~\ref{prop:scale} and the common
positive lower endpoint give \(M_i\ge c' i^2\) for large \(i\).
When a record is set, \(\sqrt{\xi_i}\ge\sqrt{c'}\,i\).
The bound on the square-root means therefore implies only a
bounded number of records in every dyadic interval of indices.
Conversely \(M_i\le C i^2\) and \(M_i\ge c'i^2\) force at least
one new record between consecutive powers of any integer larger
than \(\sqrt{C/c'}\). In particular for bounded prescribed
sequences the number of extra points is optimal in order.

\subsection{Retaining observation times as well}

On a fixed block with discrete diagonal symmetries modulo scalars,
suppose one rate is added at each step and all designs are feasible
and of minimum size. If two columns both retain every previous
measurement time at all sufficiently large stages, their schedules
must eventually coincide.
Indeed let \(D_e,D_f\) be their monic polynomials at one stage.
At the next stage they become \(D_e A,D_f B\) with \(A,B\)
monic quadratics. By \eqref{eq:lie} and discreteness,
\(A'/A-B'/B\) vanishes at all old nodes. Its numerator
\(A'B-AB'\) has degree at most two, so once there are three
old nodes one has \(A=B\). From that point on the ratio
\(D_e/D_f\) is fixed. Its derivative vanishes at infinitely
many distinct rates, making the ratio constant and hence one
by monicity. Thus it is impossible to keep all time positions
indefinitely while continuing to require asynchrony.

\section{The same series for continuous measures}\label{sec:notes}

Let \(0<r_1<r_2<\cdots\) and fix \(0<a<r_1\).
On the compactified positive axis \([0,\infty]\) the change
\[
 u=\frac{t-a}{t+a},\qquad \gamma_i=\frac{r_i+a}{r_i-a}>1
\]
gives
\[
 \frac{t+a}{t+r_i}=-\frac{2a}{r_i-a}\frac1{u-\gamma_i},\qquad
 1-\big(\gamma_i-\sqrt{\gamma_i^2-1}\big)
          =\frac{2\sqrt a}{\sqrt{r_i}+\sqrt a}.
\]
By Akhiezer's density theorem \cite[Thm.~5.4]{pinkus}, the span
of the normalized kernels on the left fails to be dense in
\(C([0,\infty])\) exactly when \(\sum_i r_i^{-1/2}<\infty\).
This classical condition is therefore also equivalent to the
existence, on the example cone, of feasible asynchronous designs of
minimum size for \(\rates_0\cup\{Mr_1,\ldots,Mr_n\}\) for every
\(n\ge0\), with a single \(M\) satisfying \(Mr_1>\max\rates_0\).
Necessity follows by applying Theorem~\ref{thm:series} to the
entire increasing list including the four initial rates.
The sampling result requires actual simple negative roots in
each column and one fixed cone across all prefixes.

Here is a direct continuous version with exact multiplicities.
Write \(\Omega=\mathbb C\setminus(-\infty,0]\) and
\(S_\mu(z)=\int_0^\infty (z+t)^{-1}\,d\mu(t)\) for a finite
positive measure on \([0,\infty)\).

\begin{theorem}\label{thm:density}
Let \(m_i\) be positive integers.
If \(\sum_i m_i/\sqrt{r_i}=\infty\), equality of the values and
derivatives through order \(m_i-1\) of two such transforms at
each \(r_i\) implies equality of the measures.
If the sum converges, there is an uncountable family of strictly
positive real analytic probability densities on \((0,\infty)\)
with identical finite moments of every integer order, positive
and negative. For any two distinct members the difference of
their transforms has precisely the zeros \(r_i\) in \(\Omega\),
of multiplicities \(m_i\). All pairwise density ratios may be
made uniformly as close to one as desired.
\end{theorem}

\begin{proof}
For \(\operatorname{Re}w>0\) the function
\[
 U_\mu(w)=w S_\mu(w^2)
 =\tfrac12\int_0^\infty\left(\frac1{w-i\sqrt t}
                        +\frac1{w+i\sqrt t}\right)d\mu(t)
\]
has nonnegative real part. Hence
\(C_\mu=(U_\mu-1)/(U_\mu+1)\) is bounded by one.
For two measures the difference \(C_\mu-C_\nu\) has zeros
of multiplicity at least \(m_i\) at \(w_i=\sqrt{r_i}\).
For any \(w_0>0\), map the half-plane to the disk taking \(w_0\)
to zero. Dividing out the first \(n\) groups of zeros gives
\[
 |(C_\mu-C_\nu)(w_0)|\le
       2\prod_{i=1}^n\left|\frac{w_i-w_0}{w_i+w_0}\right|^{m_i}.
\]
If the sequence is bounded the identity theorem already applies.
Otherwise divergence of the sum makes this limit zero.
Thus the two transforms coincide. The limit of \(xS_\mu(x)\)
at positive infinity gives the mass. The derivatives at one give
the integrals of all positive integer powers of \(1/(1+t)\).
Push the measures forward to \([0,1]\) by that map and use
polynomial density to conclude.

Suppose now the sum converges. Fix \(0<\beta<1/2\) and use the
principal branches on \(\Omega\). For \(1\le b\le2\) put
\begin{equation}\label{eq:analytic}
 B(w)=\prod_i\left(\frac{\sqrt{r_i}-w}{\sqrt{r_i}+w}\right)^{m_i},
 \qquad F_b(z)=B(\sqrt z)\exp(-b z^\beta-z^{-\beta}).
\end{equation}
On bounded sets, the deviations of the tail factors from one,
counting multiplicities, are summable. Hence away from the poles
the product converges locally uniformly and has no unlisted zeros.
It is bounded by one in the right half-plane and has unit modulus
on the imaginary axis. Thus with \(c=\cos(\pi\beta)>0\),
\[
             |F_b(z)|\le e^{-c(|z|^\beta+|z|^{-\beta})}.
\]
The two boundary values on the open cut are conjugates and
are real analytic as functions of the positive radius.
Define
\[
 h_b(t)=-\frac1\pi\operatorname{Im}F_b(-t+i0),\qquad
 p_0(t)=\frac1\pi e^{-c(t^\beta+t^{-\beta})}.
\]
Then \(|h_b|\le p_0\). Apply Cauchy's formula on a slit annulus
and take the limits to the cut, with the upper lip traversed
from left to right. The outer and inner arcs vanish by the
displayed bound, giving
\[
                         F_b(z)=\int_0^\infty\frac{h_b(t)}{t+z}\,dt.
\]
Both tails of \(p_0\) allow every integer moment.
All these moments vanish for \(h_b\).
Indeed the finite expansion
\[
 \frac1{x+t}=\sum_{j=0}^{n-1}\frac{(-t)^j}{x^{j+1}}
                      +\frac{(-t)^n}{x^n(x+t)}
\]
and dominated convergence give this successively at infinity,
since \(x^{n+1}F_b(x)\to0\). Interchange \(x,t\) in the expansion
and take \(x\downarrow0\), using \(x^{-n}F_b(x)\to0\) to obtain
each negative moment in turn.

For \(0<\eta<1\) the functions
\[
                       p_b=(p_0+\eta h_b)/\int_0^\infty p_0(t)\,dt
\]
are the required densities. Their pairwise ratios lie between
\((1-\eta)/(1+\eta)\) and its reciprocal.
When \(b_2>b_1\), the transform of their difference is
proportional to
\[
          F_{b_1}(z)\left(1-e^{-(b_2-b_1)z^\beta}\right).
\]
The second factor has no zero on \(\Omega\), since
\(\operatorname{Re} z^\beta>0\). This proves both distinctness
and the exact zero statement.
\end{proof}

The multiplicities in Theorem~\ref{thm:density} correspond to
derivatives of continuous transforms. The finite-design results
use distinct prescribed rates and distinct actual times in each
column. For example \(r_i=i^4,\ m_i=i\) gives a convergent
unweighted series and a divergent weighted one. Finite
asynchronous designs and uniqueness from the full collection of
derivatives can therefore coexist.

\paragraph{Scope.}
The scale estimates concern feasibility at some positive
deterministic error. Closely spaced roots are allowed, and none
of the root constructions asserts a uniform lower bound on the
tolerance or on numerical conditioning. The quadratic result
gives the order for the fixed example cone. Determining optimal
constants and classifying which other discrete groups admit
asynchronous designs remain separate questions.

\paragraph{Use of AI.}
OpenAI Codex assisted with mathematical development, preparation of
the manuscript, and computational checks. The general results rely
on the proofs in the text.

\end{document}